\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\definecolor{ink}{RGB}{20,64,79}
\newcommand{\runningtitle}{Degree-Six Identities and Generation Growth}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Degree-Six Identities and Growth Bases of Unbounded Algebraic Degree},
  pdfsubject={Exact lengths and critical classes of algebras},
  pdfkeywords={Algebra length, multilinear identities, critical classes, recurrence, algebraic degree}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
\fi
\newcommand{\CC}{\mathcal C}
\newcommand{\UU}{\mathcal U}
\newcommand{\VV}{\mathcal V}
\newcommand{\HH}{\mathcal H}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\Ga}{\overline G}
\newcommand{\lgm}{\log_2}
\begin{document}
\title{\textbf{Degree-Six Identities and Growth Bases\\[3pt] of Unbounded Algebraic Degree}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
We study the maximum word length needed to span a finite-dimensional algebra from a generating subspace of codimension at most $B$. Can its exponential growth base have arbitrarily large algebraic degree if no positive integer power of the base is rational? For each $w\ge1$ we construct a critical class in $4(w^2+w)$ bilinear products with base $(1+\sqrt3)^{1/(w+1)}$. Over every field the identities through degree three already determine the exact maximum length for every $B$, but defining the class requires degree six. The degree of the base over $\QQ$ and the least order of a rational linear recurrence for the maxima are both $2(w+1)$. We compute the degrees of all positive integer powers of the base. Any additional multilinear identity of degree $d$ that fails in the class lowers its logarithmic rate by at least $c/((w+1)d)$ for an absolute $c>0$. A second family with the same least defining degree has irrational logarithmic rates dense in $(0,1)$.
\end{abstract}


\section{Two degrees in a growth problem}\label{sec:intro}

Consider the sequence
\[
 1,\ 2,\ 4,\ 6,\ 10,\ 16,\ 28,\ 44,\ 76,\ \ldots
\]
in which each entry from the fifth on is twice the sum of the entries two and four places earlier. We will realize it as the exact maximum length of generation in a class of algebras with eight binary products. The even and odd subsequences separately satisfy a quadratic recurrence. Together they have growth base $\sqrt{1+\sqrt3}$ of degree four over $\QQ$.

The recurrence uses two kinds of products. One doubles a degree by multiplying vectors at the same level. The other adds the results of two consecutive doublings. We give the second kind $w$ output labels. If one output has a nonzero use, the $w$ outputs on the same inputs must be independent. This varies the dimension needed per step without changing the recurrence.

How much of the multiplication table must the identities enforce? There are two thresholds. The laws through degree three determine every maximum length in the first family. Even all laws through degree five still admit extra models. A single exchange of two leaves in a six-variable word detects the difference.

\subsection{Definitions}

Fix a field $K$. All algebras are finite-dimensional over $K$, with a finite list of bilinear products, no constants and no assumed associativity. A word is a planar full binary tree with products at internal vertices and variables at leaves. Its degree counts leaves.

A multilinear identity of degree $d\ge2$ equates to zero a linear combination of words, each using the same $d$ named variables once each. Their values may coincide.

A \emph{class} is the set of models of a possibly infinite collection of multilinear identities. A subclass is defined in the same way in the same signature. A \emph{basis} is a defining list of identities. The \emph{least defining degree} is the smallest integer $r$ for which some basis uses only identities of total degree at most $r$, or infinity if no such $r$ exists. We also consider polynomial defining lists allowing repeated variables and mixtures of total degrees. The subclasses used to test criticality are always defined by multilinear identities. Subalgebras and quotients preserve all the identities.

For a generating subspace $S$ of $A$ let $L(A,S)$ be the least integer $m$ such that words of degree at most $m$ on $S$ span $A$. Write $b=\dim A-\dim S$ for the excess dimension. For $N\ge k\ge 1$ and $B\ge0$ take the maxima over generated pairs in $\VV$ with $\dim S\ge1$,
\begin{align*}
 \Lambda_\VV(N,k)&=\max\{L(A,S): \dim A\le N,\ \dim S=k\},\\
 M_\VV(B)&=\max\{L(A,S): b\le B\}.
\end{align*}
The logarithmic rate and the growth base are
\[
 \sigma(\VV)=\lim_{B\to\infty}\frac{\lgm M_\VV(B)}{B},
 \qquad \beta(\VV)=2^{\sigma(\VV)} .
\]
We call $\VV$ \emph{critical} if its rate is positive and every proper subclass has strictly smaller rate. A \emph{critical core} is an inclusion-minimal subclass preserving the positive rate of the given class. A nonidentity of a class is a polynomial that fails to vanish on some member.

\subsection{Main results}

Throughout the first construction put
\[
 \lambda=1+\sqrt3,\qquad \ell=\lgm\lambda,\qquad D=w+1.
\]
The arithmetic degree always refers to the real number $\beta$ over $\QQ$, even when $K$ has positive characteristic.

\begin{theorem}\label{th:main}
For every integer $w\ge1$ there is a finite list of multilinear identities with coefficients in $\{0,1,-1\}$ in $4(w^2+w)$ binary products. Over every field its class $\CC_w$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item The least defining degree is six, even allowing arbitrary polynomial identities on finite-dimensional models.
\item For every $B\ge0$ and $k\ge1$,
$\Lambda_{\CC_w}(k+B,k)=M_{\CC_w}(B)$. The common value $M_w(B)$ is given in Theorem~\ref{th:exact} and satisfies
\begin{equation}\label{eq:rec}
 M_w(B+2D)=2M_w(B+D)+2M_w(B).
\end{equation}
The least order of a homogeneous linear recurrence with constant rational coefficients, even eventually, is $2D$.
\item The base $\lambda^{1/D}$ has minimal polynomial $X^{2D}-2X^D-2$. For every integer $j\ge1$ its $j$th power has degree $2D/\gcd(D,j)$ over $\QQ$. In particular none of these powers is rational.
\item If a subclass $\UU$ satisfies a multilinear nonidentity of $\CC_w$ of degree $d\ge2$, then for an absolute $c>0$,
\begin{equation}\label{eq:announced}
 \sigma(\UU)\le\frac{\ell}{D}-\frac{c}{Dd}.
\end{equation}
In particular $\CC_w$ is critical.
\end{enumerate}
\end{theorem}

Arity and defining degree therefore give no bound on the algebraic degree, even among bases with no rational positive integer power. The number of operation symbols grows with $w$. The next result varies the rate over an interval by changing the arithmetic rule.

\begin{theorem}\label{th:dense}
For integers $n\ge2$, $w\ge1$, a finite integral multilinear presentation in $n+w+w^2$ binary products defines a critical class $\HH_{n,w}$ of least defining degree six over every field. Uniformly in $K$ and $k\ge1$,
\[
 \lgm\Lambda_{\HH_{n,w}}(k+B,k)=\theta_{n,w} B+O_{n,w}(1),
 \qquad \theta_{n,w}=\frac{n+\lgm3}{n+1+w}.
\]
Imposing any multilinear nonidentity of degree $d\ge2$ lowers the rate by at least $c_{n,w}/d$, with $c_{n,w}>0$ independent of $K$. These rates are irrational and dense in $(0,1)$.
\end{theorem}

The distinction between the two results is visible on taking powers. Write $m=n+1+w$. In Theorem~\ref{th:dense}, $\beta^m=3\cdot2^n$. This gives an irrational logarithmic rate and a base of degree $m$ by Eisenstein at three, yet a positive power of the base is an integer. In Theorem~\ref{th:main} even the smallest field degree among all positive powers is two.

\subsection{Related work and scope}

Guterman and Kudryavtsev developed length bounds for nonassociative algebras, related characteristic sequences to additive chains and obtained Fibonacci bounds for quadratic algebras \cite{GK20,GK21}. They also treated slow growth and realizable length values at a given dimension \cite{GK22,GK24}. Here we optimize over a fixed identity class at each excess dimension. We use the length profiles of \cite{Li1} and the critical cores of \cite{Li2,Li4}. Minimal varieties at a fixed exponent also occur in polynomial identity theory \cite{GZ}. That exponent measures multilinear codimension growth. Our independent variable is the dimension outside the generating subspace.

It is important to separate unbounded algebraic degree from the restriction on powers. For example a length profile $2^{\ceil{B/q}}$ already has base $2^{1/q}$ of degree $q$, by Eisenstein at two. The $q$th power of this base is always two. Our first construction combines the exclusion of \emph{every} rational positive integer power with a sharp identity bound, exact finite lengths and a quantitative loss of rate under all proper multilinear restrictions.

Tree permutations for linear groupoid identities and finite bases involving mediality are studied in \cite{PV,Kelly}. Lehtonen and Waldhauser describe bracketing identities of linear quasigroups via congruences on left and right leaf depths \cite{LW}. Our tables have several products and forbidden compositions. In Section~\ref{sec:windows} the exact integer level of each named leaf distinguishes terms even when the phases agree. Two leaves at that level can occur at different depths.

Section~\ref{sec:budget} determines how many dimensions an output needs when used again. Section~\ref{sec:gap} recovers entire multiplication tables from nearly optimal words. Section~\ref{sec:dense} treats the second family by following one path. Section~\ref{sec:threshold} compares the least degree needed to enforce the rate with the least degree needed to define the class.

\subsection{A preliminary reduction}\label{sec:grading}

Let $F_m$ be the span of words of degree at most $m$ on $S$, with $F_0=0$. The associated graded algebra $G=\bigoplus_{m\ge1}F_m/F_{m-1}$ has $G_1=S$, dimension $\dim A$ and last nonzero degree $L=L(A,S)$. Every multilinear identity of $A$ holds in $G$. On homogeneous inputs take lifts and project the identity to the component of their total degree. All words have that degree, so the assertion follows by multilinearity.

For clarity we verify that the rate exists. Choose homogeneous basis vectors above degree one among products of earlier basis vectors, ordered by degree $a_1\le\cdots\le a_b$, and put $a_0=1$. Then $a_j\le2a_{j-1}$, giving $1\le M_\VV(B)\le2^B$. Zero-product algebras supply the lower bound. The span of the basis vectors with indices strictly greater than $j$ is an ideal by positivity of degrees. In the quotient, $G_1$ generates to length $a_j$, so $a_j\le M_\VV(j)$. In $G$ enlarge $G_1$ by the first $j$ vectors. The new excess is $b-j$, and words of length at most $M_\VV(b-j)$ in the enlarged space have old degree at most $a_jM_\VV(b-j)$. They span $G$, hence this bounds $L$. For $b\le B+C$ choose $j=\min(b,B)$ to obtain
\[
 M_\VV(B+C)\le M_\VV(B)M_\VV(C).
\]
Subadditivity of the logarithm gives the limit and $0\le\sigma(\VV)\le1$.

\section{A multiplication table and a sharp basis}\label{sec:windows}

\subsection{How to read the labels}

At each integer $i$ put a level $U_i$ with basis $u_{i,a}$, $1\le a\le w$, followed by a level $V_i$ with one vector $v_i$. The only nonzero basis products are
\begin{equation}\label{eq:table}
 P_i^{ab}(u_{i,a},u_{i,b})=v_i,\qquad
 Q_i^a(v_i,v_{i-1})=u_{i+1,a}.
\end{equation}
The subscripts on products are read modulo four. Those on vectors are integers. For example, $P_i^{ab}$ also acts on the indicated inputs at $i+4$, but vanishes if the inputs are taken from levels $i$ and $i+4$. We use all ordered pairs $(a,b)$. The table has $4w^2$ products of the first kind and $4w$ of the second.

A \emph{window} is a finite interval of the ordered levels
$\ldots,U_i,V_i,U_{i+1},V_{i+1},\ldots$, including all coordinates at each selected level and keeping the entries of \eqref{eq:table} internal to the interval. A subinterval is a subquotient. First truncate above its upper end, then take the subalgebra on the remaining levels from its lower end on. Define $\CC_w$ by the common multilinear identities of all windows. Only the windows are given bases and levels. The operations of an arbitrary model act on one vector space, with no level or coordinate decomposition assumed.

Assign the positive real masses $\lambda^i,2\lambda^i$ to $U_i,V_i$. They increase in the displayed order and add in each product by $\lambda^2=2\lambda+2$. These masses serve only to order tree positions. They require no realization in the field $K$.

\subsection{A finite test for a polynomial}

The \emph{type} of a position specifies $U$ or $V$, a phase modulo four, and a coordinate in the $U$ case. Each product prescribes its ordered input types and its output type. A word is \emph{coherent} if these prescriptions match across every internal edge. In a coherent word choose a fixed integer representative of the output phase at the root. Propagating \eqref{eq:table} downwards then determines all integer indices uniquely. The \emph{profile} records the root type and the lifted level and coordinate of each named leaf. Changing the chosen representative translates the whole assignment by a multiple of four.

\begin{lemma}\label{lem:profile}
In every multilinear degree $d\ge2$, the identities of $\CC_w$ are spanned by incoherent words and differences of coherent words with identical profiles. Each multilinear nonidentity of degree $d$ fails in a window on at most $d+1$ consecutive integer indices.
\end{lemma}

\begin{proof}
An internal mismatch forces zero. For a coherent word, fix a basis vector at which to read the output coefficient. If its type agrees with the root, its integer index forces a single tuple of input vectors in the full table. On this tuple the coefficient is one whenever the inputs and output belong to the window. Indeed every intermediate mass lies between the smallest input mass and the output mass. A window contains all the corresponding levels and coordinates.

Thus basis evaluations read off exactly the sums of coefficients within profiles. Conversely any such sum can be read by taking a sufficiently long window. Vanishing of each sum is equivalent to the stated spanning assertion over any field. On a descending path, only a $Q$ can lower the integer index, by at most two. The products alternate between $P$ and $Q$ along the path, so its total drop is at most $2\ceil{(d-1)/2}\le d$. This gives the window bound.
\end{proof}

\subsection{Exchanging two subtrees}

\begin{proposition}\label{prop:basis}
A finite basis consists of the cubic zeros at mismatched internal edges in both slots, together with all coherent differences of equal profile through degree six on standard sets of distinct variables.
\end{proposition}

\begin{proof}
A subtree may be compressed to one variable. To exchange two incomparable subtrees, retain the two paths from their lowest common ancestor, compressing the targets and every side branch. If this pattern has $r$ internal vertices, the exchange uses $r+1$ variables. For targets of the same lifted level the exchanged pattern has the same profile. At a $U$ level carry the coordinate with the contents and change the corresponding input indices of the parent products. Both indices can be chosen independently, even at a common parent.

We prove by descending mass that any two positions on the same lifted level can exchange contents. A position can hold a variable or an entire subtree. Positions of equal mass are incomparable. We may first permute larger positions, perform a local exchange, and undo the permutations. These preparatory moves treat the transported subtrees as units, so their inverses still apply with the altered contents.

\smallskip
\noindent\emph{Two positions at $V_i$.}
Each is either the left input of $Q_i$ or the right input of $Q_{i+1}$. If the two roles coincide, the parents lie at the same $U_j$, with $j=i+1$ or $i+2$. Neither parent is the root, since the two are incomparable. Every such nonroot $U_j$ lies under a $P_j$. By the induction at $U_j$ move the parents into sibling slots under one $P_j$. Exchanging the targets now uses three internal vertices.

In the mixed case the $Q_i$ parent cannot be the root, since a larger $Q_{i+1}$ occurs. Its parent is $P_{i+1}$. If necessary, exchange this $V_{i+1}$ subtree with the left input of the indicated $Q_{i+1}$. The targets now occur as $x,z$ in
\[
 Q_{i+1}\bigl(P_{i+1}(Q_i(x,y),s),z\bigr),
\]
possibly with the two $P_{i+1}$ slots reversed. We suppress coordinate labels. The two routes to $V_i$ now have lengths three and one. The common lifted level is what makes this exchange possible. The exchange again uses three internal vertices.

\smallskip
\noindent\emph{Two positions at $U_i$.}
If they share a parent, exchange them there. Otherwise they have distinct $P_i$ parents. Apply the preparations just described for those two $V_i$ positions, carrying each parent intact. Open the two parents for the final exchange. This adds two internal vertices to the previous bound of three, giving at most six variables.

\smallskip
To finish, align two trees of identical profile in decreasing order of mass. The already aligned vertices specify the available positions at the current level. The profile prescribes the named leaves to place there. The other positions must use the unique kind of operation producing that level. Every nonroot internal $U$ coordinate can be set to one by a cubic identity, for instance
\begin{equation}\label{eq:coord}
 P_i^{ab}(Q_{i-1}^a(x,y),z)=
 P_i^{a'b}(Q_{i-1}^{a'}(x,y),z),
\end{equation}
and likewise in the second slot. This leaves the root and leaf coordinates fixed. Proceeding through the finite set of levels aligns all labels, with the input indices of a parent finalized when its children are aligned. Lemma~\ref{lem:profile} now proves the assertion.
\end{proof}

\subsection{A smallest witness for one exchange}

Set all coordinate labels equal to one in the word
\[
 T(a,b,c,d,x,y)=P_1\bigl(Q_0(P_0(a,b),x),Q_0(P_0(c,d),y)\bigr).
\]
The exchange
\begin{equation}\label{eq:exchange}
 T(a,b,c,d,x,y)=T(c,b,a,d,x,y)
\end{equation}
preserves the profile. It changes the partition of the four $U_0$ leaves into sibling pairs.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=0.86cm,y=.8cm, every node/.style={inner sep=1.8pt,font=\small},
 op/.style={text=ink},sel/.style={circle,fill=ink!11,draw=ink,inner sep=2pt}]
\foreach \shift/\leftname/\rightname in {0/a/c,8/c/a}{
\begin{scope}[xshift=\shift cm]
\node[op] (r) at (0,3) {$P_1$};
\node[op] (l) at (-1.7,2) {$Q_0$};
\node[op] (h) at (1.7,2) {$Q_0$};
\node[op] (i) at (-2.4,1) {$P_0$};
\node[op] (j) at (1,1) {$P_0$};
\node (x) at (-1,1) {$x$}; \node (y) at (2.4,1) {$y$};
\node[sel] (a) at (-3,0) {$\leftname$};\node (b) at (-1.8,0) {$b$};
\node[sel] (c) at (.4,0) {$\rightname$};\node (d) at (1.6,0) {$d$};
\draw[ink!80,line width=.55pt] (r)--(l)--(i)--(a) (i)--(b) (l)--(x) (r)--(h)--(j)--(c) (j)--(d) (h)--(y);
\end{scope}}
\node at (4.3,1.5) {$=$};
\end{tikzpicture}
\caption{The six-variable exchange. The two marked leaves have the same lifted level. In the separating algebra the left tree gives $t$ and the right tree gives zero.}
\label{fig:exchange}
\end{figure}

\begin{proposition}\label{prop:small}
The least dimension of an algebra satisfying all multilinear identities of $\CC_w$ through degree five and failing \eqref{eq:exchange} is $w+4$.
\end{proposition}

\begin{proof}
First use $w+5$ basis vectors $g,e,f,v,u_1,\ldots,u_w,t$. Put $g$ at $V_{-1}$, both $e,f$ at coordinate one of $U_0$, $v$ at $V_0$, the $u_a$ at $U_1$ and $t$ at $V_1$. Use only
\begin{equation}\label{eq:tiny}
 P_0^{11}(e,e)=P_0^{11}(f,f)=v,\qquad
 Q_0^a(v,g)=u_a,\qquad P_1^{ab}(u_a,u_b)=t
\end{equation}
as nonzero basis products. All edge zeros hold. On any basis tuple giving a nonzero word, lift the root to its actual level. A second word of the same profile must have the same named inputs at those levels. All its intermediate levels lie in the indicated interval. Moreover the number of internal positions at each level is forced. Descend from the root, subtracting at each level the prescribed leaves from the positions supplied by higher vertices.

Only $P_0$ can distinguish the two copies of a coordinate. Two occurrences require two $Q_0$ parents and a joining $P_1$, hence at least six leaves. With a single occurrence, the two inputs are exactly the named $U_0$ leaves, so the test that both are $e$ or both are $f$ is unchanged. All other matching products are forced by \eqref{eq:tiny}. Thus both words have the same value through degree five. Lemma~\ref{lem:profile} proves the required low-degree identities.

Now take the span of $e+g,f,v,u_1,\ldots,u_w,t$. This is a subalgebra of dimension $w+4$, since all products in \eqref{eq:tiny} land in the span of $v,u_1,\ldots,u_w,t$. For $a=b=x=y=e+g$ and $c=d=f$, the two sides of \eqref{eq:exchange} give $t$ and zero. This proves the upper bound even in characteristic two.

For the converse let $J=\{z:P_0^{11}(z,A)=0\}$ in any separating algebra $A$. With $b,d,x,y$ fixed, $T$ induces a bilinear map $(A/J)\times(A/J)\to A$ in the slots of $a,c$. Here $A/J$ is only a vector space quotient. In dimension at most one every such map is symmetric, so $\dim A/J\ge2$. After interchanging $a,c$ if necessary take a failing evaluation with left side $t\ne0$. Put
\[
 h=P_0^{11}(a,b),\qquad u_j=Q_0^j(h,x),\qquad z=Q_0^1(P_0^{11}(c,d),y).
\]
The $w+2$ vectors $h,u_1,\ldots,u_w,t$ all lie in $J$ by the edge zeros. For each $j$ the map $P_1^{j1}(-,z)$ sends $u_j$ to $t$ by \eqref{eq:coord} and kills the others, including $h,t$. The map $Q_0^1(-,x)$ sends $h$ to $u_1\ne0$ and kills the rest. This proves independence and the claimed minimum.
\end{proof}

\begin{lemma}\label{lem:poly}
If a finite-dimensional algebra $A$ satisfies every multilinear identity through degree $m$ of a class $\VV$, it satisfies every polynomial identity of $\VV$ of total degree at most $m$.
\end{lemma}

\begin{proof}
Use the ideal $I=(t)$ of $K[t]/(t^{m+1})$. Give $A\otimes I$ each product of $A$ tensored with multiplication in $I$. On simple tensors all terms of a multilinear identity have the same second factor, and all degrees above $m$ vanish. Hence $A\otimes I$ belongs to $\VV$. Evaluate the given polynomial on $a_i\otimes t$. Reading the coefficients of $t,\ldots,t^m$ gives its homogeneous parts on the $a_i$ separately, including for repeated variables. Their sum vanishes. This uses no polarization.
\end{proof}

Propositions~\ref{prop:basis} and \ref{prop:small} and Lemma~\ref{lem:poly} prove Theorem~\ref{th:main}\textup{(i)}. The dimension minimum refers specifically to \eqref{eq:exchange} with all coordinates fixed to one.

\section{The maximum at each dimension}\label{sec:budget}

\subsection{Counting outputs that have a further use}

Let $G$ be the grading of Section~\ref{sec:grading} for a generated pair in $\CC_w$, of excess $b$ and length $L>1$. Here and in Section~\ref{sec:gap} monomials are evaluated on degree-one inputs unless otherwise stated. Put
\[
 \Ann G=\{z:\mu(z,G)=\mu(G,z)=0\text{ for every product }\mu\},
 \qquad \Ga=G/\Ann G .
\]
The annihilator is homogeneous, as can be seen by testing against each homogeneous input. Above degree one, group all monomial outputs of a given degree in $\Ga$ by their output types. For each $m>1$ and phase $i$, let $U_i(m)$ be the subspace of $\Ga_m$ spanned by all outputs of the $Q_{i-1}^a$ over all $a$, and let $V_i(m)$ be the corresponding span for the $P_i^{ab}$. A \emph{record} is a pair $(m,U_i)$ or $(m,V_i)$ for which that subspace is nonzero. Its dimension is the dimension of the subspace. Here and below a phase level uses $i$ modulo four, and a $U$ record groups all $w$ coordinates together. Equivalently some output with these data has a nonzero use as an input in $G$.

Add one final record for a chosen nonzero monomial of degree $L$ in $G$, at its output phase level. This is the only record at $L$. Every nonleaf child in a nonzero monomial in $G$ gives a record, since its parent uses it. Write $p,q$ for the numbers of $U,V$ records including the final record. Let $t$ count the nonfinal $U$ records of dimension greater than $w$ in $\Ga$.

\begin{lemma}\label{lem:cost}
At any degree above one in $\Ga$ the distinct output types span a direct sum. Each nonzero $U$ record there has dimension a positive multiple of $w$. Consequently
\begin{equation}\label{eq:cost}
 wp+q+wt\le b+w-1 .
\end{equation}
\end{lemma}

\begin{proof}
Test a relation in $\Ga$ by lifting the outputs to $G$ and multiplying in any slot with any other argument. The result in $G$ is zero. The cubic edge zeros kill every output except the one type required by the slot. Thus each type component separately belongs to $\Ann G$. It matters that the test takes values in $G$, since its result could itself be annihilated.

For a fixed degree $m$ and phase $i$ the $U_i$ outputs come from the maps
\[
 \bigoplus_{r=1}^{m-1}G_r\otimes G_{m-r}\ \longrightarrow\ \Ga_m,\qquad
 x\otimes y\longmapsto \overline{Q_{i-1}^a(x,y)}
 \quad (1\le a\le w).
\]
They have the same kernel. For each possible use of one coordinate the matching use of any other gives the very same test by \eqref{eq:coord} in the appropriate slot. All other tests vanish. Hence the images have equal dimension and add directly. Each nonfinal $U$ record costs at least $w$ dimensions, and each of the $t$ larger ones at least $2w$. All $V$ records cost at least one. The final record needs only one dimension even at $U$, accounting for the possible saving of $w-1$.
\end{proof}

Each record has one entry in a list, regardless of its dimension. Sort the degrees within the two lists, retaining multiplicities from different phases and breaking ties arbitrarily,
\[
 x_1\le\cdots\le x_p\quad(U),\qquad y_1\le\cdots\le y_q\quad(V).
\]
Set $x_{-1}=x_0=y_{-1}=y_0=1$ for leaves. We shall use the bounds
\begin{equation}\label{eq:lists}
 x_j\le2(x_{j-1}+x_{j-2}),\qquad
 y_j\le2(y_{j-1}+y_{j-2}),\qquad
 \min(x_p,y_q)\ge L/2
\end{equation}
in the respective index ranges. For a $U$ output, each nonleaf input to $Q$ comes from $P$ and is bounded by twice the larger degree of that $P$'s inputs. The two maxima use different $U$ phases if both exceed one. A leaf input to $Q$ can use the bound two from a virtual entry. This proves the first inequality. For a $V$ output each nonleaf input comes from a $Q$ with two distinct $V$ phases and is bounded by $y_{j-1}+y_{j-2}$. This gives the second. The last assertion follows by taking the larger child at the top.

\subsection{A formula for all widths}

Define $T_{-1}(x,y)=y$, $T_0(x,y)=x$ and
\[
 T_{h+1}(x,y)=2\big(T_h(x,y)+T_{h-1}(x,y)\big),\qquad
 A_h=T_h(1,1),\qquad C_h=T_h(2,1).
\]

\begin{theorem}\label{th:exact}
Write $B=Dh+r$, $0\le r<D$. For every $k\ge1$,
\begin{equation}\label{eq:exact}
 \Lambda_{\CC_w}(k+B,k)=M_w(B)=
 \begin{cases}
 A_h & r=0,\\
 C_h & r=1,\\
 C_{h+1}/2 & r=2,\\
 A_{h+1} & 3\le r\le w .
 \end{cases}
\end{equation}
Every value is attained in dimension exactly $k+B$ by an algebra of minimum generator dimension $k$.
\end{theorem}

\begin{proof}
Choose one producing monomial for each $V$ record, with nonzero image in $\Ga$ except at the top. If both children are leaves, call the record initial. Let $s$ be the number of initial records. Otherwise assign the record to the $U$ record of a larger child, choosing one in a tie. Scan the $V$ records in degree order, listing each assigned $U$ record at its first occurrence. If $j$ distinct $U$ records are listed, then
\begin{equation}\label{eq:assigned}
 b\ge Dj+s+\begin{cases}0&\text{top at }V,\\1&\text{top at }U.\end{cases}
\end{equation}
Indeed each listed record is used, costs $w$, and accounts for at least one $V$ record. A top $U$ record cannot be on this list.

Give each listed $U$ record of degree $m$ one bound $2m$ covering \emph{all} $V$ records assigned to it. These $V$ records have a single phase because $P_i^{ab}$ has phase $i$ at both its inputs and its output. Start with two virtual bounds of one and $s$ initial bounds of two. At the first assignment to a particular $U$ record of degree $m$, its chosen $Q$ witness has inputs that are leaves or $V$ outputs of degree strictly below $m$. Each of these nonleaf inputs precedes the assigned output in the scan, even if other records also have degree $m$. Two nonleaf inputs have different phases, so they cannot draw on the same bound. Thus $m$ is at most the sum of two distinct preceding bounds, even if their numerical values agree.

If the largest two starting bounds are $x,y$, the largest two after $j$ insertions are at most $T_j(x,y),T_{j-1}(x,y)$ by induction. This gives the following bounds on $L$, using one further sum for a top $U$.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Initial count & $(x,y)$ & Top at $V$ & Top at $U$\\
\midrule
$s=0$ & $(1,1)$ & $A_j$ & $A_{j+1}/2$\\
$s=1$ & $(2,1)$ & $C_j$ & $C_{j+1}/2$\\
$s\ge2$ & $(2,2)$ & $2A_j$ & $A_{j+1}$\\
\bottomrule
\end{tabular}
\end{center}
The differences of successive expressions in the following chain all satisfy the same recurrence with positive coefficients. Checking $j=0,1$ therefore gives
\begin{equation}\label{eq:order}
 A_j\le C_j\le2A_j\le C_{j+1}/2\le A_{j+1}\le2C_j.
\end{equation}
If $b\le B$, then $j\le h$. For $j<h$ every entry is bounded by $A_h$. For $j=h$ use the entries allowed by \eqref{eq:assigned}. At $r=0$ only the first $V$ entry fits. At $r=1$ the first $U$ entry is at most $C_h$. At $r=2$ the last $V$ entry is at most $C_{h+1}/2$. All entries are at most $A_{h+1}$. This proves the upper bound, including the trivial length one.

For attainment use one generator $g$ in a window. The table gives the additional initial vectors to generate, the effective degrees of the two $V$ inputs in the order $v_{-1},v_{-2}$, and the number of terminal coordinates.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$r$ & $g$ & Initial outputs & Input degrees & Kept at $U_h$\\
\midrule
$0$ & $v_{-2}+v_{-1}$ & none & $(1,1)$ & $0$\\
$1$ & $v_{-2}+u_{-1,1}$ & $v_{-1}$ & $(2,1)$ & $0$\\
$2$ & $v_{-2}+u_{-1,1}$ & $v_{-1}$ & $(2,1)$ & $1$\\
$3\le r\le w$ & $u_{-2,1}+u_{-1,1}$ & $v_{-2},v_{-1}$ & $(2,2)$ & $r-2$\\
\bottomrule
\end{tabular}
\end{center}
In each row append all $h$ pairs $U_i,V_i$ for $0\le i<h$. If the last column is positive append $U_h$ and quotient out the unused coordinates there. This is allowed because the last level annihilates the window. Start the window at the earliest summand of $g$ and stop at the last required level. In the resulting window or terminal quotient take the subalgebra $A(g)$ generated by $g$. Only dimensions in $A(g)$ count. For example, at $B=0$ the window includes $U_{-1}$, whereas $A(g)=Kg$.

To check generation, the initial $P$ products on $g,g$ give precisely the indicated initial outputs. The first $Q_{-1}$ uses the components at $V_{-1},V_{-2}$, both read from $g$ in row one. The next $Q_0$ uses $v_0$ and the $V_{-1}$ component. Each use is made only if its output level is present. Formula~\eqref{eq:table} requires exact integer indices, and the summands of $g$ have distinct phases. Thus no product with $g$ adds any other term. Thereafter successive $Q$ and $P$ products generate all appended vectors.

The vector $g$, the initial outputs and the retained appended vectors have disjoint supports. They span a subalgebra by the product check, and each is generated by $g$. They therefore form a basis of $A(g)$, of size $1+Dh+r$. Give $g$ degree one and add degrees under the stated products. The preceding check gives a grading, so the last degree is necessary as well as sufficient. The first $h$ pairs give the recurrence $T_h$ on the input degrees in the table, with the starting degree used when $h=0$. A terminal $U$ takes the next sum, half the next recurrence value. This yields \eqref{eq:exact} with excess exactly $B$. Finally adjoin $k-1$ independent annihilator generators. The quotient by the span of all products has dimension $k$, proving minimality.
\end{proof}

\begin{example}
At width three the first three blocks, with one row per value of $h$, are
\[
\begin{array}{c|rrrr}
 h\backslash r &0&1&2&3\\ \hline
 0&1&2&3&4\\
 1&4&6&8&10\\
 2&10&16&22&28
\end{array}
\]
The last value in each row equals the first in the next. At the end of a word a single coordinate can suffice. At an internal level the slot tests require all three.
\end{example}

\subsection{The recurrence and the field degree}

Each residue class in \eqref{eq:exact} obeys the quadratic recurrence in $h$. This proves \eqref{eq:rec}. Write $\mu=1-\sqrt3$. The initial values $A_0=1,A_1=4$ of the numerical sequence give
\[
 A_h=\frac{4-\mu}{\lambda-\mu}\lambda^h+
        \frac{\lambda-4}{\lambda-\mu}\mu^h .
\]
Since $|\mu|<1<\lambda$ and $A_h\le M_w(B)\le A_{h+1}$, the ratio $M_w(B)/\lambda^{B/D}$ is bounded above and below by absolute positive constants. Thus $\lgm M_w(B)=B\ell/D+O(1)$ with an absolute error bound.

The resulting base $\beta=\lambda^{1/D}$ is a root of
\[
 f(X)=X^{2D}-2X^D-2.
\]
The polynomial is Eisenstein at two. If $\beta^m$ were rational for some integer $m>0$, then $\lambda^m$ would be rational and equal to $(1-\sqrt3)^m$, contradicting the different absolute values. Finally $f$ annihilates the sequence under the forward shift. Any polynomial in $\QQ[X]$ giving an eventual recurrence and coprime to $f$ would, by B\'ezout's identity, force the sequence to vanish eventually. Consequently every nonzero polynomial giving an eventual recurrence is divisible by $f$. This proves Theorem~\ref{th:main}\textup{(ii)}.

\begin{corollary}\label{cor:powers}
For every integer $j\ge1$ and $g=\gcd(D,j)$,
\[
 \QQ(\beta^j)=\QQ(\beta^g),\qquad
 [\QQ(\beta^j):\QQ]=2D/g .
\]
\end{corollary}

\begin{proof}
The field $\QQ(\beta^j)$ contains $\lambda^j=(\beta^j)^D$. The conjugate argument above shows that $\lambda^j$ is irrational, so it generates the quadratic field $\QQ(\lambda)$. In particular $\beta^D=\lambda$ lies in $\QQ(\beta^j)$. Choose integers $a,b$ with $aj+bD=g$. Since $\beta\ne0$, we obtain $\beta^g=(\beta^j)^a\lambda^b$. The reverse inclusion follows from $g\mid j$. Finally $\beta^g$ is a root of $X^{2D/g}-2X^{D/g}-2$, Eisenstein at two. This proves Theorem~\ref{th:main}\textup{(iii)}.
\end{proof}

\section{Recovering the table from nearly maximal length}\label{sec:gap}

To prove criticality we must find the table inside arbitrary models that come close to the rate. The first step controls the frequency of losses in the $U$ list. The second removes unnecessary $V$ outputs without paying for each extra dimension in that list. This distinction keeps the estimate uniform in $w$.

\subsection{A loss in three steps}

Call a step in the $U$ list \emph{strict} when its inequality in \eqref{eq:lists} is strict. Let $s$ now denote the number of strict steps. Set
\begin{equation}\label{eq:constants}
 \eta=-\tfrac13\lgm(1-\lambda^{-3}),\qquad
 \alpha=\eta/\ell,\qquad C=\lgm(2(\lambda-1))+3\eta,\qquad
 \nu=\frac{\lgm L-C}{\ell}.
\end{equation}

\begin{lemma}\label{lem:loss}
We have $p\ge\nu+\alpha s$ and $q\ge\nu$. In particular the quantity
\begin{equation}\label{eq:Z}
 Z=b+w-1-D\nu
 \quad\text{satisfies}\quad Z\ge w(\alpha s+t).
\end{equation}
\end{lemma}

\begin{proof}
For a strict step $j\ge4$ write $a=x_{j-1}$, $b'=x_{j-2}$, $c'=x_{j-3}$. We claim
\begin{equation}\label{eq:drop}
 x_j\le\max\{a+3b',\,2a+b'+c'\}.
\end{equation}
If $a=b'$ or $b'=c'$, one bound already equals $2(a+b')$. Otherwise $a>b'>c'$. In the proof of \eqref{eq:lists} the two maxima, in decreasing order, are bounded by $a,b'$. If the first misses $a$, the sum of the two doubled bounds is at most $4b'$. If the second misses $b'$, the sum is at most $2a+2c'$. These cases include a leaf input to $Q$. If both attain their bounds, some $P$ fails to double its larger input. Its smaller input is at most $b'$ or $c'$ according to which maximum it uses. This proves \eqref{eq:drop}.

Put $R_j=x_j+(\lambda-2)x_{j-1}$. Then $R_j\le\lambda R_{j-1}$ and a strict step $j\ge4$ gives
\begin{equation}\label{eq:block}
 R_j\le(1-\lambda^{-3})\lambda^3R_{j-3}.
\end{equation}
Indeed start the exact recurrence at $u=x_{j-4},v=x_{j-3}$. Its next two entries $B_*=2(v+u)$ and $A_*=2(B_*+v)$ dominate $b'$ and $a$. Inserting them in \eqref{eq:drop} loses at least
\[
 \min(A_*-B_*,B_*-v)\ \ge\ v+(\lambda-2)u=R_{j-3}
\]
from the exact third entry. The other summand in $R_j$ is also bounded by its exact value. This gives \eqref{eq:block}.

Selecting the last eligible strict step and then going backwards in disjoint triples captures at least $(s-3)/3$ blocks. Since $R_0=\lambda-1$ and $L\le2x_p$, we obtain $\lgm L\le p\ell+C-\eta s$. The same one-step estimate on the $V$ list gives $\lgm L\le q\ell+C$. Substituting these bounds in \eqref{eq:cost} gives \eqref{eq:Z}.
\end{proof}

\subsection{Which degrees must survive?}

Keep an index $3\le j\le p-1$ if the four steps $j-2,j-1,j,j+1$ are equalities and the $U$ record at $j$ has dimension exactly $w$ in $\Ga$. The number $E$ discarded satisfies
\begin{equation}\label{eq:exceptions}
 E\le 3+4s+t\le 3+\frac{4Z}{w\alpha}.
\end{equation}
A kept index is never the final record. Near such an index,
\[
 x_{j-2}>2x_{j-3},\qquad x_{j-1}>2x_{j-2},\qquad
 x_j>2x_{j-1},\qquad x_{j+1}>2x_j .
\]
In particular $x_{j-2},x_{j-1},x_j$ are unique entries of their respective degrees.

\begin{lemma}\label{lem:forced}
At a kept index $j$, every nonzero $Q$ monomial of degree $x_j$ in $G$ uses $V$ inputs of degrees $2x_{j-1},2x_{j-2}$, in that order. Each arises from two equal-degree $U$ inputs. If $x_j$ has phase $i$, the preceding two $U$ records have phases $i-1,i-2$ respectively. The degree $2x_j$ has a nonzero $V_i$ output in $\Ga$.
\end{lemma}

\begin{proof}
First take a witness for the recorded phase $i$. Its $Q$ product has to attain both maxima in \eqref{eq:lists} and both doublings. All nonleaf children used in $G$ give records. Since the indicated maxima exceed one and are unique, their phases must be $i-1,i-2$ in some order. Apply the same equality argument to a witness for step $j+1$, using $x_j,x_{j-1}$. Those phases must be consecutive. As $i$ and $i-2$ are not consecutive modulo four, $x_{j-1}$ has phase $i-1$. Every other nonzero $Q$ monomial of degree $x_j$ must use the same two maxima, even if its output belongs to $\Ann G$. Their unordered pair of phases uniquely determines the output phase modulo four and hence the input order. The witness at step $j+1$ also gives a $V_i$ output of degree $2x_j$ used in $G$. It survives in $\Ga$.
\end{proof}

\begin{proposition}\label{prop:window}
Each consecutive run $a,\ldots,e$ of kept indices gives a subquotient of $G$ isomorphic to the window consisting of $e-a+1$ complete pairs $U_i,V_i$ in succession, starting at the phase of $x_a$.
\end{proposition}

\begin{proof}
Work first in $\Ga$. At a kept degree $x_j$ no $V$ output can occur. Its two inputs would have degrees at most $x_{j-1}$, or one for leaves, and their sum is too small. Hence the component is exactly the $w$-dimensional $U$ record. Choose one $Q$ value surviving in this component and vary its output coordinate on the same inputs. The equal kernels and direct sum in Lemma~\ref{lem:cost} give a basis.

At $2x_j$ there is no $U$ record. For a $V$ product giving this degree both inputs must have degree $x_j$ because the next $U$ degree exceeds $2x_j$. On the basis just obtained, every matching $P$ gives the same vector by two applications of \eqref{eq:coord}, and mismatches vanish. Lemma~\ref{lem:forced} guarantees a nonzero result. Thus the entire component at $2x_j$ is a line.

Truncate $\Ga$ above $2x_e$ and take the subalgebra of degrees at least $x_a$. Between these endpoints all remaining components outside the indicated $x_j,2x_j$ are spanned by $V$ outputs. We claim that their sum annihilates this subalgebra. A surviving use of any of them would have to be in a $Q$ by the edge zeros, producing some $x_k$ in the run. Expand the inputs in monomials and lift a nonzero term to $G$. Lemma~\ref{lem:forced} requires the two degrees $2x_{k-1},2x_{k-2}$. Each is either an indicated degree in the run or is below $x_a$, since $2x_{a-1}<x_a$. Neither can be an extra degree. This proves the claim.

Quotient out this annihilating ideal. This step allows additional $V$ degrees in a run without having to discard the run. Now any surviving $P$ must use two inputs of degree $x_j$ at the corresponding phase, and any surviving $Q$ must use the two ordered lines just described. For the first two $U$ levels present, take the previously chosen bases and their common $P$ outputs. On each later level take the $w$ values of $Q$ on the two preceding $V$ basis vectors. To see that one such value survives, take a monomial with nonzero image in the given $U$ record. By Lemma~\ref{lem:forced} its inputs in $\Ga$ are nonzero scalar multiples of the two chosen $V$ vectors. Bilinearity gives a nonzero value on the vectors themselves. None of these three components is removed by the quotient. Varying the coordinate gives a basis as before. Its matching $P$ outputs supply the next line. This normalization gives exactly \eqref{eq:table}, also for a run of one or two indices.
\end{proof}

\subsection{Excluding a window}

\begin{proof}[Proof of Theorem~\ref{th:main}\textup{(iv)}]
A new multilinear identity of degree $d$ excludes a window on at most $d+1$ integer indices by Lemma~\ref{lem:profile}. All subquotients of the grading of a model of $\UU$ obey the new identity. A run of $H=d+4$ kept indices would contain a translate of the forbidden window, since shifting its start by at most three aligns its phase. Proposition~\ref{prop:window} therefore gives
\[
 \nu\le p\le H(E+1)\le 4H+\frac{4H}{w\alpha}(b+w-1-D\nu).
\]
Solving for $\nu$ and using \eqref{eq:constants} yields
\[
 \lgm L\le \frac{\ell}{D}
 \left(1-\frac{1}{1+4HD/(w\alpha)}\right)b+O_{w,d}(1).
\]
The bound also covers $L=1$ and remains valid with $B\ge b$. Passing to the rate, use $H\le3d$, $D/w\le2$ and $0<\alpha<1$. The rate loss is at least $\eta/(25Dd)$. Every proper subclass imposes some new multilinear identity, so the proof is complete.
\end{proof}

\section{Dense irrational rates with the same defining degree}\label{sec:dense}

The degree of the base in Theorem~\ref{th:main} tends to infinity while the rate tends to zero. To place rates throughout the interval we vary the number of doublings as well as the width of one level. We give the proof of Theorem~\ref{th:dense} in this section.

\subsection{A period with one tripling}

Fix $n\ge2$, $w\ge1$ and use phases modulo $q=n+1$. The main levels $U_j$ are indexed by integers. They have one vector $u_j$ except at phase two, where they have $w$ vectors $u_{j,a}$. We call phase two \emph{wide} and the other main phases \emph{ordinary}, even for $w=1$. Insert a one-dimensional intermediate level $V_j$ after each $U_j$ of phase zero. Use these and only these nonzero basis products, with congruences modulo $q$,
\begin{equation}\label{eq:dense}
\begin{aligned}
 P(u_j,u_j)&=v_j,\qquad Q(v_j,u_j)=u_{j+1} && (j\equiv0),\\
 D_1^a(u_j,u_j)&=u_{j+1,a} &&(j\equiv1),\\
 D_2^{ab}(u_{j,a},u_{j,b})&=u_{j+1} &&(j\equiv2),\\
 D_s(u_j,u_j)&=u_{j+1} &&(j\equiv s,\ 3\le s\le n).
\end{aligned}
\end{equation}
There are $2+w+w^2+n-2=n+w+w^2$ products. A \emph{transition} goes from one main level to the next and includes its intermediate level, if present. We call phase zero a tripling and all other transitions doublings. The window from $U_l$ to $U_r$ contains $r-l$ transitions, including every intervening level and coordinate. Let $\HH_{n,w}$ be the class defined by all common multilinear identities of the windows.

Set $p_0=1$ and $p_{j+1}=m_jp_j$ in both directions, where $m_j=3$ at phase zero and $m_j=2$ otherwise. Give $U_j$ mass $p_j$ and $V_j$ mass $2p_j$. These masses add and strictly increase along the levels. The profile test of Lemma~\ref{lem:profile} applies verbatim with the new types. A descending edge lowers the main index by at most one. A window of at most $d+1$ transitions therefore detects any degree-$d$ multilinear nonidentity, allowing an extra transition for an intermediate endpoint. As before subintervals are subquotients.

\subsection{The exchange bound and its sharpness}

\begin{proposition}\label{prop:densebasis}
The cubic zeros at mismatches and the coherent same-profile differences through degree six define $\HH_{n,w}$. Its least defining degree is six even for polynomial identities.
\end{proposition}

\begin{proof}
At a wide level carry coordinates with exchanged contents. Change a nonroot internal coordinate by changing the superscript of $D_1$ and the matching input index of $D_2$ simultaneously. These are cubic identities by the profile test. Thus, as in Proposition~\ref{prop:basis}, we only need to exchange contents of equal lifted levels using at most five internal vertices after preparations at higher masses.

Suppose the targets are at $U_j$ or both at $V_j$. Take the first $t>j$ for which the transition at $t$ is a doubling or a $P$ at lifted index $t$ actually occurs in the tree. A path from $U_t$ down to a target uses at most two edges. Indeed, when $j$ is a tripling, $t=j+1$ and descending through $Q$ and possibly $P$ suffices. When $j$ is a doubling, at most one intervening tripling occurs. If present it has no $P$ at that index, so its left $Q$ input is a leaf and the descent uses the right input.

If the root has mass at least $p_t$, both paths pass through $U_t$. Indeed no transition skips a main index. If the paths pass through different $U_t$ positions, a sibling pair is available. For a doubling, every nonroot $U_t$ is an input to the doubling at $t$. For a tripling, the choice of $t$ guarantees an occurrence of $P$ with two $U_t$ slots. By descending induction on mass put the two $U_t$ subtrees in those slots. Exchange inside the resulting tree and undo the preliminary permutation. The joining pattern has at most $1+2\cdot2=5$ internal vertices. If the two paths pass through the same position, or the root is below mass $p_t$, the paths are already short enough. This proves the exchange bound. Alignment from the root down and the profile test give the asserted basis.

For sharpness, write $D_{-1}$ for the last doubling of the preceding period, taking both input coordinates to be one if $n=2$. The identity interchanging $a,c$ in
\begin{equation}\label{eq:densewitness}
 D_1^1\bigl(Q(x,D_{-1}(a,b)),Q(y,D_{-1}(c,d))\bigr)
\end{equation}
preserves the profile. Give six vectors $e,f,v,g,u,t$ the levels
$U_{-1},U_{-1},U_0,V_0,U_1,U_2$, using coordinate one wherever needed. The only nonzero entries are
\[
 D_{-1}(e,e)=D_{-1}(f,f)=v,\qquad Q(g,v)=u,\qquad D_1^1(u,u)=t.
\]
A nonzero evaluation of a coherent word fixes the lifted root in this interval. Every tree of the same profile has the same numbers of internal positions at each lifted level by descending from that root. In particular no $P$ can appear, since all the $V_0$ positions of the original tree were leaves. No lower transition can appear, even if $n=2$ and $U_{-1}$ and $U_2$ have the same phase. A lower transition would require a leaf strictly below the prescribed interval.

Two bottom doublings require two $Q$ vertices and the final $D_1$, hence six leaves. Through degree five the possible single bottom pair is fixed by its two leaf names. As in Proposition~\ref{prop:small}, same-profile terms therefore agree on all basis tuples and mismatched edges vanish. In \eqref{eq:densewitness} take $a=b=e$, $c=d=f$, $x=y=g$. The values are $t$ and zero, and the subalgebra spanned by $e+g,f,v,u,t$ also separates by using $e+g$ in place of both $e,g$. Lemma~\ref{lem:poly} completes the proof.
\end{proof}

\subsection{The cost of missing a tripling}

Write $\tau=\lgm3$, $m=n+1+w$, and $\theta=(n+\tau)/m$. Starting at $U_0$ and repeating $r$ periods from its one vector gives excess $rm$ and length $(3\cdot 2^n)^r$. The masses on these levels are integer degrees generated from degree one. Taking $r=\floor{B/m}$ and adjoining $k-1$ zero-product generators gives the lower bound of Theorem~\ref{th:dense}.

For the upper bound consider the associated grading $G$ of a generated model, with excess $b$ and length $L>2$. Choose a nonzero word of degree $L$ on degree-one inputs. If its root is $P$, keep the larger child, of degree at least $L/2$. The resulting root has main type. Trace a path down to one leaf, using the following rules.
\begin{itemize}[leftmargin=1.5em]
\item At a doubling follow a largest child.
\item At a full tripling $Q(P(x,y),z)$ follow a largest of $x,y,z$. Permute it to the position of $x$. The six permutations of the three arguments agree by the profile test, so this preserves the value.
\item At every other $Q$ the first input is a leaf by coherence. Call the step short and follow the right child.
\end{itemize}
Read in reverse, the path follows $h$ consecutive main transitions (the phase of the initial leaf is prescribed by its slot). Write
\[
 1=N_0<N_1<\cdots<N_h,\qquad L/2\le N_h\le L .
\]
Let $u,v$ count doubling and tripling phases, $z$ the number of short steps among the $v$ triplings. Each full tripling has an additional nonzero output of $P$ in its open gap, at degree
\begin{equation}\label{eq:inter}
 N_{i-1}<S_i=N_{i-1}+\deg y\le2N_{i-1},\qquad S_i<N_i .
\end{equation}

At every wide main output except possibly the last main output, the following step uses this vector in one slot of a $D_2^{ab}$. Vary the preceding output index of $D_1$ over all coordinates. Testing in the same slot with the matching label gives the original nonzero product in each case, and mismatches vanish. Thus these $w$ vectors are independent. Let $k_*$ count the wide main outputs charged this way, excluding the last main output. The uncharged dimension
\[
 E=b-\big(u+2v-z+(w-1)k_*\big)
\]
is nonnegative. We have charged one dimension at each main output, the extra $w-1$ where indicated, and one at every $S_i$.

Call a doubling or full tripling slow when $N_i/N_{i-1}\le m_j-1/10$ at its phase $j$. Let $y_0$ count these steps. Each loses at least $\delta=\lgm(30/29)$ from the logarithm of its prescribed multiplier. A short step has $N_i=N_{i-1}+1$. The input at the $s$th short step is at least $s$, so the product of their ratios is at most $z+1$. Periodicity gives
\[
 u+\tau v=\theta\big(u+2v+(w-1)k_*\big)+O_{n,w}(1)
\]
by counting complete periods and the bounded ends. It follows that
\begin{align*}
 \lgm L
 &\le 1+u+\tau(v-z)+\lgm(z+1)-\delta y_0\\
 &\le \theta b-(\tau-\theta)z-\theta E-\delta y_0+\lgm(z+1)+O_{n,w}(1).
\end{align*}
Take $\gamma=\min\{(\tau-\theta)/2,\theta,\delta\}>0$. The function $\lgm(z+1)-(\tau-\theta)z/2$ is bounded above for $z\ge0$. Hence there is a constant $C_0$ depending only on $n,w$ for which
\begin{equation}\label{eq:pathloss}
 \lgm L\le\theta b+C_0-\gamma R,\qquad R=z+E+y_0.
\end{equation}
This proves the desired upper estimate, increasing the additive constant for small $L$.

\subsection{Exact stretches of a path}

\begin{lemma}\label{lem:recoverdense}
There is a set of at most $10(1+R)$ exceptional steps such that every consecutive interval of nonexceptional steps with ordinary main endpoints gives the corresponding full window as a subquotient of $G$.
\end{lemma}

\begin{proof}
Remove the first and last steps, each short or slow step, and the step immediately following each short or slow step. In a remaining step $i$ with multiplier $m_j$, all $m_j$ main inputs have degree at most $N_{i-1}$ and the sum exceeds $(m_j-1/10)N_{i-1}$. Unless all those degrees equal $N_{i-1}$, one lies strictly between $0.9N_{i-1}$ and $N_{i-1}$. It lies in the preceding gap, because the preceding ratio was greater than $1.9$. If the preceding step was a full tripling, its intermediate degree was at most $2N_{i-2}<(2/2.9)N_{i-1}$. Hence the smaller input requires an uncharged dimension. Different steps use different preceding gaps, so at most $E$ further steps need removal.

Among the charged degrees $N_i$ ($i\ge1$) and $S_i$, at most $E$ have dimension above the charged amount. At most $E$ gaps between consecutive charged degrees have another occupied degree. Remove steps whose closed intervals $[N_{i-1},N_i]$ contain such a component or gap. A component affects at most two steps. A gap affects only one step. Altogether the number removed is at most
\[
 2+2(z+y_0)+E+2E+E \le 10(1+R).
\] Removing both endpoint steps avoids charging the initial generator space or relying on a full terminal width.

For a run of steps $a,\ldots,e$ with ordinary endpoints take the subquotient
\[
 \left(\bigoplus_{l\ge N_{a-1}}G_l\right)\Big/\left(\bigoplus_{l>N_e}G_l\right).
\]
Positivity of degrees makes the numerator a subalgebra and the denominator an ideal. All components have their prescribed dimensions, and every component is spanned by values of the specified output type, including the initial line from the preceding step. At a main degree $N$ the next available degree, if any, is $2N$. Thus a product with larger input degree $N$ must use two inputs of degree $N$. At an intermediate degree $2N$ the next degree is $3N$ and any following degree is at least $6N$. The other input must have degree $N$. The edge zeros enforce the phase and the order of the two inputs.

Choose a nonzero initial vector and take the prescribed successive products. At an ordinary output with ordinary inputs the product is nonzero by the path and one-dimensionality. At a wide output take all $D_1^a$ values on the preceding vector as basis, using the independence proved above. Every matching $D_2^{ab}$ on this basis gives the same value by the cubic coordinate changes. Some matching value is nonzero, as is seen by expanding the two path inputs in this basis. This recovers every entry of \eqref{eq:dense} and excludes all other products.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:dense}]
If a subclass imposes a new multilinear identity of degree $d$, some window with at most $d+1$ transitions is excluded. Extend it by at most one period at each end to have ordinary endpoints. A run of $H=d+1+3q$ steps would include this extension in the correct phase, allowing one more period for alignment. Lemma~\ref{lem:recoverdense} forbids such a run. Thus
\[
 h\le 11H(1+R),\qquad \lgm L\le1+\tau h .
\]
Eliminating $R$ in \eqref{eq:pathloss} gives
\[
 \left(1+\frac{\gamma}{11\tau H}\right)\lgm L\le \theta b+O_{n,w}(1).
\]
This gives a rate loss of at least $\theta\gamma/(11\tau H+\gamma)$. Since $d\ge2$, one can take
\[
 c_{n,w}=\frac{2\theta\gamma}{33\tau(q+1)+\gamma}
\]
in Theorem~\ref{th:dense}.

Unique factorization makes $\lgm3$ irrational. For each $0<x<1$ choose $w=1+\floor{n(1/x-1)}$. Then $n+1+w=n/x+\varepsilon$ with $1<\varepsilon\le2$, and
\[
 |\theta_{n,w}-x|=\frac{|\lgm3-x\varepsilon|}{n+1+w}
 <\frac{8}{5(n+1+w)} .
\]
The numerator bound follows from $0<x\varepsilon<2$ and $1<\lgm3<8/5$. Letting $n$ grow proves density.
\end{proof}

\subsection{Powers of the second base}

\begin{corollary}\label{cor:secondpower}
Write $\xi=\beta(\HH_{n,w})$ and $m=n+1+w$. For $j\ge1$,
\[
 [\QQ(\xi^j):\QQ]=\frac{m}{\gcd(m,j)} .
\]
In particular $\xi^j$ is rational exactly when $m$ divides $j$.
\end{corollary}

\begin{proof}
Set $g=\gcd(m,j)$. Since $\xi^m=3\cdot2^n$ is rational, B\'ezout's identity gives $\QQ(\xi^j)=\QQ(\xi^g)$. The polynomial $X^{m/g}-3\cdot2^n$ of $\xi^g$ is Eisenstein at three.
\end{proof}

\subsection{Two classes on eight products}

The two constructions can be compared without changing the size of the signature. Use $\CC_1$ and $\HH_{2,2}$, relabelling their products in a common alphabet of size eight. In the second table the main degrees in one period are $1,3,6,12$, with an intermediate degree two and two independent outputs at degree six. The increase in dimension is $1+1+2+1=5$. This computes the length of a particular window. In the first family Theorem~\ref{th:exact} gives the maximum $M_1(5)=16$.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & $\CC_1$ & $\HH_{2,2}$\\
\midrule
Least defining degree & $6$ & $6$\\
Logarithmic rate (rounded) & $0.724992$ & $0.716993$\\
Minimal polynomial of the base & $X^4-2X^2-2$ & $X^5-12$\\
Least $j\ge1$ with $\beta^j\in\QQ$ & none & $5$\\
\bottomrule
\end{tabular}
\end{center}

Indeed $X^5-12$ is Eisenstein at three, so an exponent below five cannot suffice. Both classes lose rate under every proper multilinear restriction. Thus even at the same arity, number of symbols and least defining degree, the existence of a rational power depends on the multiplication rules.

\section{Which degrees determine the growth rate?}\label{sec:threshold}

Defining a class and determining its rate impose different requirements. For a class $\VV$ let $\VV_{\le r}$ denote the class defined by all its multilinear identities of degrees at most $r$. This is a finite-basis condition, since each multilinear word space is finite-dimensional. By Lemma~\ref{lem:poly} the same class results if all polynomial identities through degree $r$ are used.

\begin{theorem}\label{th:threshold}
Let $\VV$ be either $\CC_w$ or $\HH_{n,w}$. In the given signature the following statements hold over every field.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item $\Lambda_{\VV_{\le2}}(k+B,k)=2^B$ for all $k\ge1$ and $B\ge0$.
\item For every $r\ge3$, a subclass $\UU\subseteq\VV_{\le r}$ has rate $\sigma(\VV)$ if and only if it contains $\VV$. In particular $\VV$ is the unique critical core of $\VV_{\le r}$.
\item For $\VV=\CC_w$ and $r\ge3$ one already has
$\Lambda_{\VV_{\le r}}(k+B,k)=M_w(B)$ for all $k\ge1,B\ge0$.
\end{enumerate}
Consequently three is the least degree that forces the rate, while six is the least degree that defines the class.
\end{theorem}

\begin{proof}
In the first family retain only $P_0^{11}$ and in the second only $P$. Denote the retained symbol by $*$ and interpret it as any commutative bilinear product. Set every other product to zero. In degree two the two orders of $x*y$ form one profile containing no other monomial. The two coefficients in any quadratic identity must sum to zero, so this model satisfies every such identity. Take a basis $e_0,\ldots,e_B$ and set
\[
 e_i*e_i=e_{i+1}\quad(0\le i<B)
\]
with all other basis products zero. The degrees $2^i$ give exact length $2^B$ from $e_0$. Adjoin $k-1$ annihilator generators and use the binary upper bound in Section~\ref{sec:grading}. This proves \textup{(i)}. Both target rates are less than one. For $B\ge2$ the model already violates $(x*y)*z=0$ at $(e_0,e_0,e_1)$, a cubic mismatch in both families.

We check which laws the upper bounds and recovery arguments used. For $\CC_w$, the direct sums and coordinate tests in Lemma~\ref{lem:cost} use only the mismatch zeros and \eqref{eq:coord} in both slots. The two degree lists and the assignment of $V$ records use only the prescribed input types. These same cubic laws suffice for Proposition~\ref{prop:window}, since all other exclusions there follow from degrees and the annihilating ideal. Thus the upper bound in Theorem~\ref{th:exact} holds on $(\CC_w)_{\le3}$. Its witnesses belong to $\CC_w$, proving \textup{(iii)}.

For $\HH_{n,w}$ the path argument uses the cubic zeros, the coordinate changes at a wide level and the cubic permutations of $Q(P(x,y),z)$. Lemma~\ref{lem:recoverdense} uses only these laws and the dimension count. Thus the upper rate bound holds on $(\HH_{n,w})_{\le3}$, with the lower bound again supplied by windows.

It follows that $\VV$ and $\VV_{\le3}$ have the same rate. Every intermediate class has that rate. If $\UU\subseteq\VV_{\le3}$ fails to contain $\VV$, some defining multilinear identity of $\UU$ fails on a member of $\VV$, hence on a window. The window exclusions in Section~\ref{sec:gap} or Section~\ref{sec:dense} apply unchanged to $\UU$, giving the respective strict quantitative gaps. This proves \textup{(ii)} by $\VV\subseteq\VV_{\le r}\subseteq\VV_{\le3}$ for $r\ge3$. Finally the separating algebras in Propositions~\ref{prop:small} and~\ref{prop:densebasis} belong to $\VV_{\le5}$ and lie outside $\VV$, whereas $\VV_{\le6}=\VV$.
\end{proof}
\par\medskip
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\begin{thebibliography}{99}

\bibitem{GZ}
A. Giambruno and M. Zaicev, \emph{Minimal varieties of algebras of exponential growth},
Adv. Math. \textbf{174} (2003), 310--323.
\doi{10.1016/S0001-8708(02)00047-6}.

\bibitem{GK20}
A. E. Guterman and D. K. Kudryavtsev, \emph{Upper bounds for the length of non-associative
algebras}, J. Algebra \textbf{544} (2020), 483--497.
\doi{10.1016/j.jalgebra.2019.10.030}.

\bibitem{GK21}
A. E. Guterman and D. K. Kudryavtsev, \emph{Length function and characteristic sequences
of quadratic algebras}, J. Algebra \textbf{579} (2021), 428--455.
\doi{10.1016/j.jalgebra.2021.04.001}.

\bibitem{GK22}
A. Guterman and D. Kudryavtsev, \emph{Algebras of slowly growing length},
Internat. J. Algebra Comput. \textbf{32} (2022), 1307--1325.
\doi{10.1142/S0218196722500564}.

\bibitem{GK24}
A. Guterman and D. Kudryavtsev, \emph{Values of the length function for nonassociative algebras},
Comm. Algebra \textbf{52} (2024), 392--407.
\doi{10.1080/00927872.2023.2241533}.

\bibitem{Kelly}
D. Kelly, \emph{Groupoid identities common to four abelian group operations},
preprint, 2009. \href{https://arxiv.org/abs/0906.4401}{\mbox{arXiv:0906.4401}}.

\bibitem{LW}
E. Lehtonen and T. Waldhauser, \emph{Associativity conditions for linear quasigroups and equivalence relations on binary trees},
preprint, 2023. \href{https://arxiv.org/abs/2310.09184}{\mbox{arXiv:2310.09184}}.

\bibitem{Li1}
Y. Li, \emph{Foundations of Structural Generation: Length Profiles,
Quotient Bounds and Exponential Growth Rates}, preprint, 2026.
\href{https://hexagonmath.org/2612.09237v1}{Hexagon 2612.09237v1}.

\bibitem{Li2}
Y. Li, \emph{Growth Laws and the Existence of Critical Cores in
Algebraic Generation}, preprint, 2026.
\href{https://hexagonmath.org/2612.09241v1}{Hexagon 2612.09241v1}.

\bibitem{Li4}
Y. Li, \emph{Rigidity and Representations of Critical Cores in Algebraic Generation},
preprint, 2026.
\href{https://hexagonmath.org/2612.09253v1}{Hexagon 2612.09253v1}.

\bibitem{PV}
J. D. Phillips and P. Vojt\v{e}chovsk\'y,
\emph{Linear groupoids and the associated wreath products},
J. Symbolic Comput. \textbf{40} (2005), 1106--1125.
\doi{10.1016/j.jsc.2005.02.003}.

\end{thebibliography}
\end{document}